\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.14in,vmargin=1.04in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Five-dimensional s-cobordisms with nonhomeomorphic ends over free groups},pdfauthor={Sayed Barez},pdfsubject={Topological s-cobordism in dimension five}}
\newtheorem{theorem}{Theorem}

\title{Five-dimensional $s$-cobordisms with nonhomeomorphic ends over free groups}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every \(n\ge 2\) and \(m\ge 1\), we construct \(2^m\) compact smooth four-manifolds with a common connected boundary and the homotopy type of a wedge of \(n\) circles. Each pair is joined by a smooth five-dimensional \(s\)-cobordism whose side boundary is a product, and the ends are pairwise nonhomeomorphic. The construction also applies to finitely presented groups that surject onto the free group of rank two. We use the odd-cover nonfilling theorem of OpenAI to obtain a boundary-relative example and a cyclic cover to recover any one of the boundary markings in a larger family.
\end{abstract}

\section{Introduction}
\begin{theorem}\label{th:main}
For every finite \(n\ge2\) and \(m\ge1\) there exist \(2^m\) compact connected oriented smooth four-manifolds with the homotopy type of a wedge of \(n\) circles and a common connected parametrized boundary. Every two are joined by a smooth five-dimensional \(s\)-cobordism with the specified product on the side boundary. The ends are pairwise nonhomeomorphic as unmarked manifolds.

If \(K\) is finitely presented and surjects onto \(F_2\), the same conclusion holds with a fixed finite presentation complex for \(K\) in place of the wedge.
\end{theorem}

The theorem gives a negative answer to the compact relative \(s\)-cobordism conjecture of
Kim, Powell and Teichner \cite[Conjecture~1.6]{KPT} at every nonabelian finite free rank, as
asked by Goel \cite[Question~6.1(1)]{Goel}. The result concerns four-dimensional ends with
boundary. For ranks zero and one, the topological product theorem follows from Freedman
and Quinn \cite[Theorem~7.1A]{FQ}. Throughout, a product on the side boundary fixes the two
parametrizations of the common three-manifold.

The construction of the initial pair uses Proposition~3.2(iii) of the OpenAI preprint
\cite{B}, which rules out marked fillings of sufficiently large odd cyclic covers.
The proof checks how its hypotheses enter and uses the nonfilling theorem as an input.
The rest of the construction applies to any boundary-relative example with graph
homotopy type and surjective boundary fundamental group. It also uses Akbulut and Ruberman's
invertible boundary cobordism \cite{AR}.

\section{A nonextendable boundary map}\label{sec:deck}

Write B for the preprint \cite{B}. We use the chamber results in B, Sections 8--10.

Use B, Proposition 3.2, with group \(H\), epimorphism \(w:H\to\mathbb Z\), subgroups \(H_d=w^{-1}(d\mathbb Z)\), chamber \((P,S)\), and connected covers \((P_d,S_d)\). Thus \(H\) is nonabelian finite-rank free, \(P_d\simeq BH_d\), and \(\pi_1 S\to H\) is onto by B, Corollary 8.7. Write \(V\) for the compact smooth filling from B, Proposition 8.10, with boundary \(S_2\) and marking \(j:V\simeq P_2\) restricting to the identity on \(S_2\). For every odd \(d\ge3\) no compact oriented topological manifold with boundary \(S_d\) admits a homotopy equivalence to \(P_d\) restricting to its prescribed marking.

\emph{Claim.} The nontrivial deck involution \(\theta:S_2\to S_2\) fails to extend to a homeomorphism of \(V\).

Here are details extending the translation argument of B, Theorem 2.1, to a marked boundary. Suppose \(h\) extends \(\theta\). Use the marking to identify the deck group on \(\widetilde V\) with \(H_2\). The inverse image of the boundary is connected by surjectivity of the boundary marking. It is canonically, up to a choice of base lift, the cover \(S_H\to S\) corresponding to the kernel of \(\pi_1 S\to H\). In particular its deck transformations over \(S\) are \(H\) and the actions of \(H_2\) from the two descriptions agree. Fix \(\gamma\in H\) with \(w(\gamma)=1\). A lift \(u\) of \(h\) can be chosen to act on \(S_H\) by \(\gamma\), since any other lift restricts to a member of the same coset. Consequently \(ugu^{-1}=\gamma g\gamma^{-1}\) for \(g\in H_2\), by restriction to the boundary.

Set \(L=\ker w\). On \(X=\widetilde V/L\), \(u\) descends to \(h'\) commuting with the deck translation \(T\) induced by \(\gamma^2\). Lift a circle map on \(V\) representing \(w/2\) on \(H_2\) to a height \(\tau:X\to\mathbb R\), so \(\tau(Tx)=\tau(x)+1\). Compactness of \(V\) gives a compact fundamental set, whence \(\tau\) is proper and \(|\tau h'-\tau|\) is bounded by some \(c\). For an integer \(r>c+1\), \(T^rh'\) increases height by an amount in \([r-c,r+c]\), generating a free properly discontinuous cocompact action. Every orbit meets the compact band of heights from 0 to \(r+c\).

The resulting compact manifold \(Y\) has universal cover \(\widetilde V\), which is contractible. The deck group is generated by \(L\) and \(\gamma^{2r}u\), whose action on \(S_H\) identifies it precisely with \(H_{2r+1}\). Indeed every word has normal form \(k(\gamma^{2r}u)^a\), and the boundary action reads \(k\gamma^{(2r+1)a}\), injective by applying \(w\). The boundary is therefore \(S_{2r+1}\) with exactly its prescribed marking. The quotient is oriented, since the boundary deck action preserves the induced orientation and all maps preserve the interior side of the boundary. The classifying map to \(P_{2r+1}\) is a homotopy equivalence, with the given marking up to homotopy on the boundary, and can be made equal there by collar extension. This contradicts B, Proposition~3.2(iii), proving the claim.

\section{Opposite surgeries and their intersection matrix}\label{sec:surgeries}

In B, Section~8, let \(D_2\) be the smooth double chamber before the removal of the hyperbolic pairs. The choice \(+\) selects red terminal caps at vertex 0 and blue at vertex 1. The choice \(-\) reverses the colors. For each sign the construction of B, Proposition 8.10, gives a family of disjoint framed hyperbolic pairs \((u_i^\pm,g_i^\pm)\) in \(D_2\), with one intersection within each pair. The chamber deck involution takes one family to the other after permutation of the indices. We choose the second family by translating the first.

The needed \emph{mixed} matrix is
\[
                 \lambda(u_i^+,g_j^-)=\delta_{ij}
                       \quad\text{over }\mathbb Z[H_2].
\]
Indeed B, Lemma 8.5, permits the terminal cap to be chosen independently on every upper torus. Choose the positive cap on the \(a\)-branch and the negative cap on the \(b\)-branch of each lifted body. The \(a\)-compression disk is the one used in \(u^+\), and the compressed rim torus on the \(b\)-side is exactly \(g^-\). Closing the former by a meridian in the replacement piece creates no new intersections with the latter. To check the group-ring detail, the rim annulus meets just its own \(a\)-collar once. Every extra crossing is in a cap chart. Hold fixed a sheet of the \(a\)-disk and one of the two outer copies of the \(b\)-compression disk. The two inner parallel sheets have opposite signs and identical group labels because the loop changing between them is the other upper-torus generator, bounded by the unused cap in the exterior. The inner pairs therefore cancel separately. Signs and whiskers normalize each remaining diagonal entry. The calculation gives the algebraic intersection matrix.

Do framed two-sphere surgery on the \(u^+\) system to obtain \(V_+\), and separately on the \(g^-\) system to obtain \(V_-\). Within a punctured \(S^2\times S^2\) neighborhood of a geometric pair, surgery on either factor leaves a ball. In the unpunctured model the result is \(S^2\times D^2\cup D^3\times S^1=\partial(D^3\times D^2)\), and the omitted ball can be taken standard in the unaffected region. Thus \(V_+\) is the filling \(V\) from Section~\ref{sec:deck} and \(V_-\) is its deck-translated version. The deck map extends between them with boundary \(\theta\), by identifying the ball replacements, topologically by coning the boundary identifications. A homeomorphism \(V_+\to V_-\) equal to the identity on \(S_2\) would therefore contradict Section~\ref{sec:deck}.

Reverse the first surgery trace and concatenate it with the second. The result \(W:V_+\leadsto V_-\) has a product on \(S_2\) and only handles of indices two and three. Its middle level is \(D_2\). The fundamental groups of all levels and \(W\) are identified by the traces. For each family this follows by decomposing \(D_2\) into its connected exterior and punctured \(S^2\times S^2\) summands glued on three-spheres, and comparing with the replacements by balls. The attaching circles of the reversed two-handles lie in those balls. The relative universal chain complex of the handles has a single differential, the intersection matrix of the three-handle attaching spheres \(g^-\) with the two-handle belt spheres \(u^+\). It is the identity up to orientations, lifts, and ordering, by the mixed calculation. This gives a simple homotopy equivalence from the initial end, and the reversed dual matrix gives the same from the final end. Hence \(W\) is an s-cobordism. No boundary-preserving product exists by the preceding paragraph.

\section{Recovering any one input from a rank-two pair}\label{sec:ranktwo}

Use \(m\) independent copies of the pair just constructed, each of rank \(r=\operatorname{rank}H_2\). All operations use collared faces and rounded corners. In cobordisms apply them in product with the interval. Gluing common products preserves end equivalences by homotopy pushout, and simplicity follows by torsion additivity along the common face. Zero torsion maps to zero under change of group.

\emph{Transfer principle.} Sections~\ref{sec:ranktwo}--\ref{sec:marking} apply to any pair of compact connected oriented smooth four-manifolds of the homotopy type of a finite connected graph, joined by a smooth s-cobordism with a product on their common connected boundary, provided no homeomorphism between them respects that boundary marking and the boundary group surjects. They give arbitrarily many unmarked homeomorphism types already at rank two. This implication is independent of B. The input rank must be at least two by \cite[Theorem~7.1A]{FQ}.

\subsection{A family with common boundary}

For each copy \(b\) take a genus-\(r\) three-dimensional handlebody \(R_b\subset S_2\) whose inclusion in either filling is an equivalence. Thicken an embedded based graph reading a free basis, possible by boundary surjectivity and general position of arcs. The same basis works at both ends by the product side and end equivalences. Take a tree with one loop at each of \(r\) leaves.

Use the first \(mr\) powers of two starting at 1 as offsets \(s_{bi}\) modulo \(d=2^{mr+1}\). All ordered nonzero differences are distinct. Their absolute values are below \(d/2\), and the 2-adic valuation of a positive difference determines the smaller power.

Take the boundary connected sum \(N=A\natural X\) of two copies of \(S^1\times D^3\), with generators \(a,x\). In its boundary place disjoint handlebodies \(T_b\) thickening trees with \(r\) leaf loops. For loop \(bi\) take a product longitude of \(X\). Route its stem from a root in the \(A\) part through the \(a\)-direction with winding \(s_{bi}\) before crossing the neck to \(X\). Fix the paths used to read winding in a little ball. The stems can be made disjoint away from their prescribed vertices and disjoint from a spare product longitude in \(A\).

In \(\partial X=S^1\times S^2\) place the longitudes at distinct equatorial points, and a spare one at the north pole. Put the neck in a small southern ball. Connect to the equator from the south along distinct meridians at one circle coordinate, leaving the northern meridian strips clear. The spare \(a,x\) loops can be based by paths missing the trees.

For a sign vector \(\epsilon\) glue \(V_{\epsilon_b}\) to \(N\) along \(R_b=T_b\) by fixed orientation reversing identifications matching loops. Call the result \(M_\epsilon\). The remaining boundary \(M\) is common and connected, since the complement of a thickened graph in a connected three-manifold is connected. The inclusion \(N\to M_\epsilon\) is a homotopy equivalence by gluing along the equivalences \(R_b\to V_{\epsilon_b}\).

The spare loops still generate. Glue the appropriate Section~\ref{sec:surgeries} cobordism, its reverse or the product for each index to \(N\times I\) along the indicated faces. This gives the asserted s-cobordisms at rank two.

\subsection{Selecting one sign}

Suppose a homeomorphism of two ends is the identity on \(M\). Choose a differing index \(b_0\). In the cyclic cover \(a\mapsto1,\ x\mapsto0\) modulo \(d\), it lifts to the identity on the full boundary since the same based boundary loops generate. The central \(A\) lifts to one \(S^1\times D^3\), with an \(X_j\) at each residue. Each \(T_b\) lifts separately at each \(v\) because its loops are conjugates of \(x\). This copy uses the longitudes in \(X_{v+s_{bi}}\). Its filling lifts separately too.

Retain just \(J=\{s_{b_0i}\}\). Attach product-framed 2-handles on the lift of the spare \(a\) and on the spare longitudes in \(X_j\) for \(j\notin J\). The homeomorphism extends by identity. The modified central piece \(N'\) is a four-ball with the \(r\) retained \(X_j\) as boundary summands by 1/2 cancellation. The root \((b_0,0)\) keeps every loop. Every other \((b,v)\) keeps at most one, since two would give an equality of ordered nonzero differences, forcing \(b=b_0,\ v=0\).

\subsection{Replacing each other copy by a collar}

In each discarded \(X_j\), the northern strips from its equatorial longitudes up to the spare tube now end in disjoint meridian disks of the surgery solid torus. Their unions, trimmed at the little tubes of the longitudes, are disjoint disks in \(\partial N'\) exterior to all the lifted handlebodies. Their boundary curves run longitudinally once around the respective leaf tubes on the side away from the stems.

For each nonroot handlebody \(T\), thicken those disks to three-dimensional 2-handles on \(T\) to give \(B_T\subset\partial N'\). The \(B_T\) are mutually disjoint and miss the root handlebody. Each 2-handle cancels just one leaf handle geometrically, so \(B_T\) is a ball or solid torus, generated in the latter case by the surviving longitude.

Insert a collar \(B_T\times I\) between the central piece and its filling, identifying \(T\) in the bottom face with \(R_b\) in the filling. The top face \(B_T\) now meets the central piece. This just adds a collar along a boundary submanifold, rounding corners at its edge. The collar and exposed boundary identifications are the same on both sides.

To see the boundary identification, glue \(B_T\times I\) onto \(N'\) along the top. The result identifies with \(N'\) carrying the bottom \(B_T\) to the original \(B_T\), by extending a boundary collar and reparametrizing near its edge. This identification is made before attaching the fillings. Its restriction on the common exposed boundary is therefore independent of the signs. 

Write \(U=V_{\epsilon_b}\cup_T(B_T\times I)\) and \(C=\overline{\partial U\setminus B_T}\). The top \(B_T\to U\) is a homotopy equivalence since \(T\to V_{\epsilon_b}\) was one. The analogous cobordism between the two choices of \(U\) is an s-cobordism by product gluing. Freedman--Quinn \cite[Theorem~7.1A]{FQ} therefore supplies a homeomorphism relative to its entire boundary since the group is trivial or infinite cyclic. We may use the same \(U\) on the two sides when specifying a cap.

Attach \(-U\) along the exposed \(C\) on both sides. The alleged homeomorphism extends by identity, regardless of its behavior in the interior. The new piece \(E=U\cup_C(-U)\) is a collar on \(B_T\), relative to the naturally parametrized boundary. Indeed \(U\times I\), viewed sideways and with collars, is a cobordism from \(B_T\times I\) to \(E\). The former includes by an equivalence. The boundary of \(U\) is connected by duality, and \(C\) is connected by removing a ball or a knot neighborhood. Its group surjects onto that of \(U\) by a longitude on the common torus in the cyclic case.

Van Kampen thus identifies \(\pi_1E\) with \(\pi_1U\), since the two quotient maps are identical. Relative Poincaré--Lefschetz duality over the group ring gives acyclicity relative to \(E\) from the equivalence on the first face. Whitehead's theorem and vanishing Whitehead group give an s-cobordism, and Freedman--Quinn \cite[Theorem~7.1A]{FQ} gives the asserted relative product. The resulting product allows removal of each cap by a homeomorphism fixing the marked boundary.

\subsection{The root pair}

After absorbing the disjoint collars, we have just the root filling attached to \(N'\) along the root handlebody \(T_0\). We claim that \((N',T_0)\) is itself a collar pair.

Cut each surviving \(X_j\) across a slice \(\{\text{point}\}\times D^3\) away from its neck and the incident stem. Each cut meets \(T_0\) in one standard disk on the boundary of the slice, since there is precisely one root longitude in that summand. The cut \(N'\) is a four-ball and the cut \(T_0\) is a three-ball in its boundary. Each of the \(2r\) new three-ball faces meets the latter ball along a separate disk. The union of these faces and the cut \(T_0\) is a three-ball, with complementary three-ball by three-dimensional Schoenflies.

Compare with the identical cuts of \(T_0\times I\) along disk products. Identify the cut \(T_0\) with its bottom copy. Extend this identification to one face of each pair by the ball extension theorem and use the regluing maps to define it on the opposite face. They agree on the intersection disks by construction. Extend over the complementary ball, then over the four-ball by coning. Regluing gives the claimed homeomorphism of pairs. The comparison uses the boundary faces of the cut handlebody.

Absorb this last collar, always using the same boundary identifications for both ends. The resulting homeomorphism between the two root fillings fixes \(S_2\), contradicting Section~\ref{sec:surgeries}. Each operation either lifted the homeomorphism to a cover or extended it over a marked attachment. This proves pairwise separation with markings.

\section{Changing the fundamental group}\label{sec:group}

For \(K\twoheadrightarrow F(a,x)\), present \(K\) on lifts of \(a,x\) and finitely many \(z_i\) in the kernel, adjusting extra generators by inverse lifts. Every relator dies freely when the \(z_i\) are erased. Express it as a product of conjugates of the \(z_i^{\pm1}\).

Add 1-handles for the \(z_i\). On the new boundary take a small disk per relator. Join its rim by thin bands, in product order and along the conjugating paths, to signed parallel copies of the standard generator loops for the \(z_i\). All paths are available by boundary surjectivity. Use disjoint arcs by general position, then thicken. Keep a spare longitude per new handle, with disjoint radial strips toward it from its parallels as in Section~\ref{sec:ranktwo}. Attach 2-handles with the band framings, always using products on the cobordisms. The result has the homotopy type of the presentation complex by adjoining the displayed cells to a graph model. The boundaries remain connected.

A homeomorphism relative to the common boundary extends across further handles killing the spare \(z_i\) loops. Put these attachments first in the diagram. They cancel the new 1-handles. Each remaining attaching curve bounds its disk with bands and the separate meridian disks in the new surgery solid tori, prolonged along the clear strips. These disks are disjoint, with the zero framing by the band construction. Attach product 3-handles on the spheres formed by the disks and the parallel core disks \(D^2\times\{\mathrm{pt}\}\) on the new boundary \(D^2\times\partial D^2\) of the relator handles. These cancel the relator handles and recover the Section~\ref{sec:ranktwo} pair with the original boundary identification. This is impossible. For \(F_n\) just add \(n-2\) free generators.

\section{Removing the boundary marking}\label{sec:marking}

We need a fact about a cobordism of three-manifolds from the proof of Akbulut and Ruberman \cite[Lemma~2.3, Corollary~2.5, Proposition~2.6 and Section~3]{AR}. Their application concerned smooth structures. We use their construction of the cobordism itself, which depends only on the closed connected oriented three-manifold \(M\) at its incoming end.

There is a smooth cobordism \(L:M\leadsto Y\) with a chosen inverse on the outgoing side \(L'\), meaning \(L\cup_Y L'\cong M\times I\) with its markings. Every self-diffeomorphism of \(Y\) extends over \(L\) by a diffeomorphism whose restriction is isotopic to the identity on \(M\) (the claim in their proof of Theorem A). By three-dimensional smoothing \cite[Section~1.1]{Powell}, any self-homeomorphism of \(Y\) is isotopic to a diffeomorphism. Applying isotopies in collars at the two ends therefore extends the actual homeomorphism by one equal to the identity on \(M\), including all possible mapping classes.

\emph{Homotopy type check.} For this construction \(M\hookrightarrow L\) is a homotopy equivalence. Indeed \(L\) replaces solid torus factors of a link neighborhood times the interval by concordance exteriors \(Z\). Each has incoming solid torus \(P\), the unknot exterior, and outgoing knot exterior with intervening torus collar \(Q\). By Proposition 2.6 the group of \(Z\) is infinite cyclic, generated by the meridian by the ordinary homology calculation. Thus \(P\) induces an isomorphism and \(Q\) a surjection on fundamental groups. Put \(\Lambda=\mathbb Z[t,t^{-1}]\).

The relative cellular complexes of \((Z,P)\) and \((Z,Q)\) over \(\Lambda\) have zero homology in degrees 0 and 1 by connectedness of both lifted faces and simple connectivity of the universal cover. Split off contractible pairs in degrees 0 and 1 using projectivity, first splitting the surjection onto degree zero, then onto its projective kernel in degree one. The dual complex for \((Z,Q)\) consequently has zero cohomology below degree two and torsion-free cohomology in degree two, a submodule of a projective module. By triad duality \(H_i(Z,P;\Lambda)\) vanishes above two and is torsion-free in degree two. Ordinary relative Euler characteristic is zero by Alexander duality or Mayer--Vietoris for the concordance and its exterior. This is also the Euler characteristic after tensoring with \(\mathbb Q(t)\), so the torsion-free module has rank zero and vanishes.

Hence \(P\to Z\) is an equivalence by Whitehead. The other piece and all gluing tori are products over the interval. Gluing equivalences gives the assertion about \(M\to L\).

Now append \(L\) to every end along the same boundary \(M\), and \(L\times I\) to every cobordism. The ends retain their homotopy types. The cobordisms are still simple by the Section~\ref{sec:ranktwo} gluing argument. If two new ends were homeomorphic, compose on the target with the extension of the inverse boundary homeomorphism, acting trivially on the old end. The resulting homeomorphism fixes \(Y\). Glue on the identity of \(L'\) and absorb the marked product \(L\cup_Y L'\) to obtain a homeomorphism fixing the original \(M\). Sections~\ref{sec:ranktwo} and \ref{sec:group} forbid this. This proves Theorem~\ref{th:main}. \(\square\)


\begin{thebibliography}{9}
\raggedright

\bibitem{AR}
S.~Akbulut and D.~Ruberman, \emph{Absolutely exotic compact 4-manifolds},
Comment. Math. Helv. 91 (2016), 1--19.
\href{https://doi.org/10.4171/CMH/375}{doi:10.4171/CMH/375}.

\bibitem{FQ}
M.~H. Freedman and F.~Quinn, \emph{Topology of 4-manifolds},
Princeton Mathematical Series 39, Princeton University Press, 1990.

\bibitem{Goel}
D.~Goel, \emph{The four-dimensional topological surgery conjecture is false},
\href{https://hexagonmath.org/2612.02018v2}{Hexagon 2612.02018v2}, 2026.

\bibitem{KPT}
M.~H. Kim, M.~Powell and P.~Teichner, \emph{The round handle problem},
Proc. Amer. Math. Soc., 2021.
\href{https://arxiv.org/abs/1706.09571}{arXiv:1706.09571}.

\bibitem{B}
OpenAI, \emph{Nonhomeomorphic closed aspherical four-manifolds with the same homotopy type},
\href{https://github.com/openai/math/tree/main/preprints/Nonhomeomorphic-closed-aspherical-four-manifolds-with-the-same-homotopy-type-October-4-2026}{preprint}, October 4, 2026.

\bibitem{Powell}
M.~Powell, \emph{Mapping class groups of 3-manifolds},
\href{https://www.maths.gla.ac.uk/~mpowell/MCGs_3_manifolds-notes.pdf}{lecture notes}, Section 1.1.

\end{thebibliography}
\end{document}